\documentclass{amsart}
\usepackage{setspace}
\usepackage{a4}
\usepackage{amsthm}
\usepackage{latexsym}
\usepackage{amsfonts}
\usepackage{graphicx}
\usepackage{textcomp}
\usepackage{cite}
\usepackage{enumerate}
\usepackage{amssymb}
\usepackage{hyperref}
\usepackage{amsmath}
\usepackage{tikz}
\usepackage[mathscr]{euscript}
\usepackage{mathtools}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{definition}[theorem]{Definition}

\newtheorem{problem}[theorem]{Problem}

\newtheorem{remark}[theorem]{Remark}

\title{This is the title}
\usepackage{fancyhdr}

\begin{document}
\hrule\hrule\hrule\hrule\hrule
\vspace{0.3cm}	
\begin{center}
{\bf{Ultrametric Bourgain-Figiel-Milman, Enflo Type and Mendel-Naor Cotype Problems}}\\
\vspace{0.3cm}
\hrule\hrule\hrule\hrule\hrule
\vspace{0.3cm}
\textbf{K. MAHESH KRISHNA}\\
School of Mathematics and Natural Sciences\\
Chanakya University Global Campus\\
NH-648, Haraluru Village\\
Devanahalli Taluk, 	Bengaluru  North District\\
Karnataka State, 562 110, India\\
Email: kmaheshak@gmail.com \\

Date: \today
\end{center}

\hrule\hrule
\vspace{0.5cm}
%--------------------------------------
\textbf{Abstract}: We ask for ultrametric  version of following three: (1) Bourgain-Figiel-Milman Theorem, (2) Enflo Type, (3) Mendel-Naor Cotype.



\hrule

%\tableofcontents
\hrule

 \section{Ultrametric Bourgain-Figiel-Milman Problem}
  Let $\mathcal{X}$ and $\mathcal{Y}$ be finite dimensional normed linear spaces such that $\dim (\mathcal{X})=\dim(\mathcal{Y})$. The \textbf{Banach-Mazur distance} between $\mathcal{X}$ and $\mathcal{Y}$ is defined as 
  \begin{align*}
  	d_{BM}(\mathcal{X}, \mathcal{Y})\coloneqq \inf\{\|T\|\|T^{-1}\|: T: \mathcal{X} \to \mathcal{Y} \text{ is invertible linear operator}\}.
  \end{align*}
  For $n \in \mathbb{N}$, let $(\mathbb{R}^n, \langle \cdot, \cdot \rangle)$ be the standard Euclidean Hilbert space. Following wonderful  result says that every finite dimensional Banach space has a subspace which is close (in the Banach-Mazur distance) to the Euclidean space.
   \begin{theorem}\cite{DVORETZKY, ALBIACKALTON} \label{DA}\textbf{(Dvoretzky-Milman Theorem)}
  		There is a universal constant $C>0$ satisfying the following property: If $\mathcal{X}$ is any $n$-dimensional real Banach space and $0<\varepsilon < \frac{1}{3}$, then for every natural number 	
  		\begin{align*}
  			k\leq C \frac{\varepsilon^2}{|\log \varepsilon|} \log n,
  		\end{align*}
  		there exists  a $k$-dimensional Banach subspace $\mathcal{Y}$ of $\mathcal{X}$ such that 
  		\begin{align*}
  			d_{BM}(\mathcal{Y}, (\mathbb{R}^k, \langle \cdot, \cdot \rangle))<1+\varepsilon.
  	\end{align*}
  \end{theorem}
 We refer  \cite{MILMANSCHECHTMAN, MILMAM, MILMAN1992, FIGIEL2, SZANKOWSKI, MATOUSEK, MATSAKPLICHKO, PISIERBOOK, GORDONGUEDONMEYER, FIGIEL, FIGIEL3, FIGIELLINDENSTRAUSSMILMAN, SCHECHTMAN, GORDON2, PISIERBOOK2} for more information on Dvoretzky-Milman theorem. With Theorem \ref{DA}, we ask about the metric space version of that. Let $\mathcal{M}$ and $\mathcal{N}$ be finite metric spaces with $o(\mathcal{M})=o(\mathcal{N})$. Given a map $f: \mathcal{M} \to \mathcal{N}$, define 
 \begin{align*}
 	\|f\|_{\operatorname{Lip}}\coloneqq \sup\left\{\frac{d(f(x), f(y))}{d(x,y)}: x, y \in \mathcal{M}, x \neq y \right\}.
 \end{align*}
 The \textbf{Bourgain-Figiel-Milman distance} between $\mathcal{M}$ and $\mathcal{N}$ is defined as 
  \begin{align*}
 	d_{BFM}(\mathcal{M}, \mathcal{N})\coloneqq \inf\{\|f\|_{\operatorname{Lip}}\|f^{-1}\|_{\operatorname{Lip}}: f: \mathcal{M} \to \mathcal{N} \text{ is injective}\}.
 \end{align*}
 In 1986, Bourgain, Figiel and Milman proved the following nonlinear Dvoretzky theorem \cite{BOURGAINFIGIELMILMAN}.
 \begin{theorem}\cite{BOURGAINFIGIELMILMAN} \label{BFM}(\textbf{Bourgain-Figiel-Milman Theorem})
 	For every $\varepsilon >0$, there is a universal constant $C(\varepsilon)>0$ satisfying the following: Every finite metric space $\mathcal{M}$ contains a subset  $\mathcal{N}$ satisfying following conditions.
 	\begin{enumerate}[\upshape(i)]
 		\item There is an injective map $f: \mathcal{N} \to \ell^2 (\mathbb{N}, \mathbb{R})$ such that 
 		\begin{align*}
 		d_{BFM}(\mathcal{N}, f(\mathcal{N}))\leq 1+\varepsilon.
 		\end{align*}
 		\item 
 		\begin{align*}
 			o(\mathcal{N})\geq C(\varepsilon)\log (o(\mathcal{M})).
 		\end{align*}
 	\end{enumerate}
 Further, following holds: If $\varepsilon <1$, then we can take 
 \begin{align*}
 	C(\varepsilon)=\frac{c_1\varepsilon}{\log (\frac{c_2}{\varepsilon})} \quad \text{ for some } c_1>0, c_2>0.
 \end{align*}
\end{theorem}
 We will formulate problem based on Theorem \ref{BFM} to ultrametric spaces.  
 \begin{definition} \cite{SCHIKHOF}
  Let $\mathcal{M}$ be a set. A map $d: \mathcal{M}\times \mathcal{M} \to  [0, \infty)$ is said to be an \textbf{ ultrametric} if it satisfies following conditions. 
 	 \begin{enumerate}[\upshape(i)]
 	 	\item $d(z, z)=0$ for all $z \in \mathcal{M}$. If $x, y \in \mathcal{M}$ are such that $d(x, y)=0$, then $x=y$. 
 	 	\item $d(x, y)=d(y, x)$ for all $x, y \in \mathcal{M}$.
 	 	\item $d(x, y)\leq \max\{d(x, z), d(z, y)\}$ for all $x, y, z \in \mathcal{M}$.
 	 \end{enumerate}
  In this case, $(\mathcal{M}, d)$ is called as an \textbf{ultrametric space}.
 \end{definition}
Let $\mathbb{K}$ be a non-Archimedean valued field. We define 
\begin{align*}
	c_0 (\mathbb{N}, \mathbb{K})\coloneqq \left\{\{a_n\}_{n}: a_n \in \mathbb{K}, \forall n \in \mathbb{N}, \lim_{n \to \infty}a_n=0\right\}
\end{align*}
equipped with the ultra-norm 
\begin{align*}
	\|\{a_n\}_{n}\| \coloneqq \max_{n \in \mathbb{N}}|a_n|, \quad \forall \{a_n\}_{n} \in c_0 (\mathbb{N}, \mathbb{K})
\end{align*}
and the p-adic inner product 
\begin{align*}
	\langle \{a_n\}_{n}, \{b_n\}_{n}\rangle \coloneqq \sum_{n=1}^{\infty}a_nb_n, \quad \forall \{a_n\}_{n}, \{b_n\}_n \in c_0 (\mathbb{N}, \mathbb{K}).
\end{align*}
Then $	c_0(\mathbb{N}, \mathbb{K})$ is a non-Archimedean Banach space which is also a p-adic Hilbert space \cite{KALISCH, GARCIASCHIKHOF}.
We now ask for  ultrametric version of Bourgain-Figiel-Milman theorem. 
\begin{problem} (\textbf{Ultrametric Bourgain-Figiel-Milman Problem}) $\mathbb{K}$ be a non-Archimedean valued field. For  every $\varepsilon >0$, whether there is a universal constant $C(\varepsilon, \mathbb{K})>0$ satisfying the following: Every finite ultrametric space $\mathcal{M}$ contains a subset  $\mathcal{N}$ satisfying following conditions.
 	\begin{enumerate}[\upshape(i)]
 		\item There is an injective map $f: \mathcal{N} \to c_0(\mathbb{N}, \mathbb{K})$ such that 
 		\begin{align*}
 			d_{BFM}(\mathcal{N}, f(\mathcal{N}))\leq 1+\varepsilon.
 		\end{align*}
 		\item 
 		\begin{align*}
 			o(\mathcal{N})\geq C(\varepsilon, \mathcal{A})\log (o(\mathcal{M})).
 		\end{align*}
 	\end{enumerate}
 	
 \end{problem}

\section{Ultrametric Enflo Type  and  Mendel-Naor Cotype  Problems}
  Let $\mathcal{H}$ be a Hilbert space, $n\in \mathbb{N}$. Recall that for any $n$ points $h_1, \dots , h_n \in \mathcal{H}$, we have 
  \begin{align}\label{H2}
  	\frac{1}{2^n}\sum_{\varepsilon_1, \dots,  \varepsilon_n \in \{-1, 1\}}	\left\|\sum_{j=1}^{n}\varepsilon_j h_j\right\|^2=\sum_{j=1}^{n}\|h_j\|^2.
  \end{align}
  Equality (\ref{H2}) motivated the definition of Type and Cotype for Banach spaces. 
  \begin{definition}\cite{ALBIACKALTON}
  	Let $1\leq p \leq 2$. A Banach space $\mathcal{X}$ is said to be of \textbf{(Rademacher) Type $p$} if there exists $T_p(\mathcal{X})>0$ such that 
  	\begin{align*}
  		\left(\frac{1}{2^n}\sum_{\varepsilon_1, \dots,  \varepsilon_n \in \{-1, 1\}}	\left\|\sum_{j=1}^{n}\varepsilon_j x_j\right\|^p\right)^\frac{1}{p}	\leq T_p(\mathcal{X})\left(\sum_{j=1}^{n}\|x_j\|^p\right)^\frac{1}{p},  \quad \forall 	x_1, \dots , x_n \in \mathcal{X}, ~\forall n \in \mathbb{N}.
  	\end{align*}
  \end{definition}
  \begin{definition}\cite{ALBIACKALTON}
  	Let $2\leq q  <\infty$. A Banach space $\mathcal{X}$ is said to be of  \textbf{(Rademacher) Cotype $q$} if there exists $C_q(\mathcal{X})>0$ such that 
  	\begin{align*}
  		\left(\sum_{j=1}^{n}\|x_j\|^q\right)^\frac{1}{q}\leq C_q(\mathcal{X}) \left(\frac{1}{2^n}\sum_{\varepsilon_1, \dots,  \varepsilon_n \in \{-1, 1\}}	\left\|\sum_{j=1}^{n}\varepsilon_j x_j\right\|^q\right)^\frac{1}{q}, \quad \forall 	x_1, \dots , x_n \in \mathcal{X}, ~\forall n \in \mathbb{N}.
  	\end{align*}	
  \end{definition}
There is a vast literature on Type-Cotype of Banach spaces, see  \cite{LATALAOLESZKIEWICZ, SZAREK, HANDBOOK1, HANDBOOK2, ALBIACKALTON, LIQUEFFELEC1, LIQUEFFELEC2,  DIESTELJARCHOWTONGE, IVANISVILIVANHANDELVOLBERG, MAUREY}.

In 1970, Enflo introduced the notion of Type for metric spaces \cite{ENFLO, MENDELNAOR}.
\begin{definition} \cite{ENFLO, MENDELNAOR} Let $p>0$.  A metric space  $(\mathcal{M}, d)$ is said to be of \textbf{Enflo Type} $p$ if there exists $E_{p}(\mathcal{M})>0$ satisfying following conditions: For every $n \in \mathbb{N}$ and for every $f: \{-1, 1\}^n \to \mathcal{M}$ it holds 
	\begin{align*}
		&\left(\frac{1}{2^n}\sum_{\varepsilon_1, \dots,  \varepsilon_n \in \{-1, 1\}}	d(f(\varepsilon_1, \dots,  \varepsilon_n), d(-\varepsilon_1, \dots,  -\varepsilon_n))^p\right)^\frac{1}{p}	\leq\\
		& E_p(\mathcal{M})\left(\sum_{j=1}^{n}\frac{1}{2^n}\sum_{\varepsilon_1, \dots,  \varepsilon_n \in \{-1, 1\}}	d(f(\varepsilon_1, \dots, \varepsilon_{j-1}, \varepsilon_{j}, \varepsilon_{j+1}, \dots,  \varepsilon_n), d(\varepsilon_1, \dots, \varepsilon_{j-1}, -\varepsilon_{j}, \varepsilon_{j+1}, \dots,  \varepsilon_n))^p\right)^\frac{1}{p}.
	\end{align*}
\end{definition}
In 2008, Mendel and Naor introduced the notion of Cotype for metric spaces \cite{MENDELNAOR}. 
\begin{definition} \cite{MENDELNAOR}
Let $q>0$. A metric space  $(\mathcal{M}, d)$ is said to be of \textbf{Mendel-Naor Cotype} $q$ if there exists $\Gamma_{q}(\mathcal{M})>0$ satisfying following conditions: For every $n \in \mathbb{N}$, there exists an even integer $m \in \mathbb{N}$ such that  for every $f: \mathbb{Z}_m^n \to \mathcal{M}$ it holds 
\begin{align*}
	&\sum_{j=1}^n\frac{1}{m^n}\sum_{x \in \mathbb{Z}_m^n}d\left(f\left(x+\frac{m}{2}e_j, f(x)\right)\right)^q \\
	&\leq \Gamma_{q}(\mathcal{M})^qm^q\frac{1}{m^n}\sum_{x \in \mathbb{Z}_m^n}\frac{1}{3^n}
\sum_{\varepsilon \in \{-1, 0, 1\}^n}d(f(x+\varepsilon), f(x))^q, \quad \varepsilon=(\varepsilon_1, \dots, \varepsilon_n), 
\end{align*}
where $\{e_j\}_{j=1}^n$ is the standard basis for $\mathbb{R}^n$. 
\end{definition}
We now ask for  ultrametric versions of  Enflo Type and Mendel-Naor Cotype.
  \begin{problem} 
  	\textbf{(Ultrametric Enflo Type Problem)} Whether there is a way to define ultrametric Enflo Type? 
  \end{problem}
 \begin{problem} 
	\textbf{(Ultrametric Mendel-Naor Cotype Problem)} Whether there is a way to define ultrametric Mendel-Naor Cotype? 
\end{problem}
Note that there are  also  notions  of Type for metric spaces by Bourgain, Milman and Wolfson \cite{BOURGAINMILMANWOLFSON} and by Ball \cite{BALL}. These  lead to following problems. 
 \begin{problem} 
	\textbf{(Ultrametric Bourgain-Milman-Wolfson Type Problem)} Whether there is a way to define ultrametric Bourgain-Milman-Wolfson Type? 
\end{problem}
 \begin{problem} 
	\textbf{(Ultrametric Markov/Ball Type Problem)} Whether there is a way to define ultrametric Markov/Ball Type? 
\end{problem}
\begin{remark}
In 2026,  we formulated non-Archimedean John, non-Archimedean Dvoretzky-Milman, non-Archimedean Type-Cotype and non-Archimedean Kwapien problems which are still open \cite{MAHESHKRISHNA}.
\end{remark}

 \bibliographystyle{plain}

\end{document}